\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,needspace}
\usepackage[letterpaper,hmargin=1.06in,top=.93in,bottom=.92in]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{17568A}
\usepackage[colorlinks=true,allcolors=linkblue]{hyperref}
\newcommand{\papertitle}{The factorial sum of
  \texorpdfstring{\(\sigma_2-J_2\)}{\unichar{963}\unichar{8322}\unichar{8722}J\unichar{8322}} is irrational}
\hypersetup{pdfauthor={twinheterodox},pdftitle={\papertitle},
  pdfsubject={Linear independence of factorial series in arithmetic progressions}}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}

\newcommand{\one}{\mathbf 1}
\newcommand{\F}{\mathcal F}
\newcommand{\Ssum}{\mathcal S}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title{\Large\bfseries\papertitle}
\author{twinheterodox\\[-1pt]{\small Prepared with Codex}}
\date{December 4, 2026}

\begin{document}
\maketitle
\begin{abstract}
We prove that \(\sum_{n\ge1}(\sigma_2(n)-J_2(n))/n!\) is irrational.
Here \(\sigma_2(n)\) is the sum of the squares of the divisors of \(n\),
and \(J_2(n)\) counts the ordered pairs of residues whose coordinates
together with \(n\) have greatest common divisor one.
More generally, we prove joint rational linear independence of \(1,e\)
and the factorial series for the divisor functions \(\sigma_k\)
(\(k\ge0\)) and the Jordan totients \(J_k\) (\(k\ge1\)). For each fixed modulus,
\(1\) and the residue-class factorial sums of these functions and the
constant function are jointly independent. With weight \(1/n!\) on
each ordered tuple modulo \(n\), the fractions of the total weight
carried by primitive tuples in dimensions \(k\ge1\), together with
\(1\), are also linearly independent over \(\Q\).
\end{abstract}

\section{The quadratic difference}

Let \(\sigma_2(n)\) be the sum of the squares of the positive divisors
of \(n\). The Jordan totient \(J_2(n)\) counts the \emph{primitive}
ordered pairs \((a,b)\) of residues modulo \(n\), those with
\(\gcd(a,b,n)=1\). At a prime \(p\), the divisors \(1,p\) give
\(\sigma_2(p)=p^2+1\), and only \((0,0)\) fails to be primitive, so
\(J_2(p)=p^2-1\). The difference is exactly \(2\) at every prime.
At \(n=6\), the four divisors contribute \(1+4+9+36=50\), and
\(24\) of the \(36\) pairs are primitive. Is the factorial sum of
these differences irrational? We prove that it is.

In degree \(k\), the divisor sum \(\sigma_k(n)\) adds the \(k\)th powers
of the divisors of \(n\), and \(J_k(n)\) counts the ordered \(k\)-tuples
with \(\gcd(a_1,\ldots,a_k,n)=1\). For each prime \(p\mid n\), a fraction
\(p^{-k}\) of all tuples have every coordinate divisible by \(p\).
Inclusion-exclusion gives the product formula for \(J_k\)~\cite[\S1]{jordan}.
\[
 \sigma_k(n)=\sum_{d\mid n}d^k\quad(k\ge0),\qquad
 J_k(n)=n^k\prod_{p\mid n}(1-p^{-k})\quad(k\ge1).
\]
Thus \(J_1=\varphi\) is Euler's totient and \(\sigma_0=\tau\) counts divisors.
Write \(\alpha_k=\sum_{n\ge1}\sigma_k(n)/n!\) and
\(\gamma_k=\sum_{n\ge1}J_k(n)/n!\) in their respective ranges.

\begin{theorem}[The quadratic difference and independence across degrees]\label{thm:all}
The factorial sum
\[
                \sum_{n=1}^{\infty}\frac{\sigma_2(n)-J_2(n)}{n!}
                   =\alpha_2-\gamma_2
\]
is irrational. More generally, \(1,e,\alpha_0\) and all the pairs
\(\alpha_k,\gamma_k\) for \(k\ge1\) are jointly linearly independent over \(\Q\).
\end{theorem}

In particular, subtracting any rational multiple of the Jordan sum from
the divisor sum still gives an irrational number. A rational value \(q\)
for \(\alpha_2-r\gamma_2\), with \(r\in\Q\), would give the nontrivial
relation \(\alpha_2-r\gamma_2-q\cdot1=0\).

\subsection*{Earlier results}
The degree-one pair has a classical antecedent. Erd\H{o}s and
Straus~\cite[Theorem~3.7]{es} proved, for factorial denominators, the
independence of \(1,\alpha_1,\gamma_1\) together with
\(\sum_{n\ge1} h(n)/n!\) for integer \(h(n)\) nonzero infinitely often
and satisfying \(\lvert h(n)\rvert<n^{1/2-\delta}\) eventually for
some \(\delta>0\). Taking \(h(n)=u+v\tau(n)\) for integers \(u,v\)
not both zero already gives independence of \(1,e,\alpha_0,\alpha_1,\gamma_1\).
Indeed \(\tau\) is unbounded and satisfies
\(\tau(n)\ll_\varepsilon n^\varepsilon\).
The quadratic difference exceeds the allowed size for that auxiliary
numerator. For every odd prime \(p\), multiplicativity gives
\(\sigma_2(2p)-J_2(2p)=5(p^2+1)-3(p^2-1)=2p^2+8\).

Tokengrinder proved the irrationality of each \(\alpha_k\) by
combining factorial tails on an arithmetic progression~\cite{tok},
and named Jordan totients as a possible extension~\cite{tokext}.
The mixed-degree divisor theorem~\cite[Theorems~1 and~3]{mixed} gives
joint independence for the \(\sigma_k\), including their restrictions
to residue classes. A separate paper on totients with arbitrary signs
at the primes treats \(\varphi\) and separates the even and odd parts
of its factorial sum~\cite[\S1]{signs}. Its divisor-weight criterion
also covers degree-one weights on \(\sigma_1\) and \(J_1\) that depend
only on \(\gcd(n,m)\)~\cite[Theorem~3]{signs}.
Here the divisor sum and the Jordan totient at \emph{each} positive
degree can both occur, with independent coefficients.

\subsection*{A consequence for primitive tuples}
Give each ordered tuple modulo \(n\) weight \(1/n!\) and sum over \(n\ge1\).
For pairs, the primitive weight is \(\gamma_2\) and the total is
\(\sum n^2/n!=2e\), since \(n^2=n(n-1)+n\). Their ratio \(\gamma_2/(2e)\)
is irrational by Theorem~\ref{thm:all}.

\begin{corollary}[Fractions of primitive tuples]\label{cor:fractions}
For \(k\ge1\), let \(R_k\) be the fraction of the total weight in dimension
\(k\) carried by primitive tuples. The numbers \(1,R_1,R_2,\ldots\)
are linearly independent over \(\Q\).
\end{corollary}
\begin{proof}
Partition the \(k\) coordinate positions according to which entries
agree. A partition with \(j\) blocks admits \(n(n-1)\cdots(n-j+1)\)
assignments modulo \(n\), of total weight \(\sum_{n\ge j}1/(n-j)!=e\).
If \(B_k\) counts the set partitions of \(k\) positions, this gives
Dobi\'nski's formula \(\sum_{n\ge1}n^k/n!=B_ke\)~\cite{bell}.
The primitive tuples have weight \(\gamma_k\), so \(R_k=\gamma_k/(B_ke)\).
Multiplying a finite rational relation among \(1,R_1,R_2,\ldots\) by \(e\)
gives a relation among \(e,\gamma_1/B_1,\gamma_2/B_2,\ldots\).
All its coefficients vanish by Theorem~\ref{thm:all}.
\end{proof}

\subsection*{Independence in residue classes}
For \(m\ge1\), \(0\le a<m\), and an arithmetic function \(F\) in
the following theorem, put
\[
       \Ssum_m(F,a)=\sum_{\substack{n\ge1\\ n\equiv a\pmod m}}\frac{F(n)}{n!}.
\]
The constant function \(\one(n)=1\) contributes \(e-1\) at \(m=1\).
At larger moduli its separate class sums can also be included.

\begin{theorem}[Independence across degrees and classes]\label{thm:classes}
Fix \(m\ge1\). The number \(1\) and all \(\Ssum_m(F,a)\), where
\(0\le a<m\) and \(F\) ranges over \(\one,\tau\) and
\(\sigma_k,J_k\) for every \(k\ge1\), are linearly independent over \(\Q\).
\end{theorem}

For instance, the even and odd parts of the primitive-pair sum can
each be given a different coefficient, independently of the even and
odd parts of the divisor-square sum. At \(m=1\), replacing \(e-1\)
by \(e\) in the presence of \(1\) gives Theorem~\ref{thm:all}.

\subsection*{Idea of the proof}
With integer numerators, rationality makes \(n!\) times the tail after
\(n\) terms an integer for all large \(n\). We combine these integers to obtain one
that tends to zero and hence vanishes. Rescaling leaves a sum of translates
of \(\sigma_K(t)/t^K\) and \(J_K(t)/t^K\), where \(K\) is the highest
degree present. At one shift their coefficients are not both zero.
For a single divisor function, one comparison of progression means detects
a nonzero coefficient~\cite[\S7]{tok}. We show how a prime and its square
separate the two coefficients, then construct the combination of tails
that produces them.

\section{What a prime square detects}\label{sec:local}

For a fixed \(k\ge1\), divide the two functions by \(t^k\) and write
\[
    D_k(t)=\frac{\sigma_k(t)}{t^k}=\sum_{d\mid t}\frac{1}{d^k},
    \qquad
    P_k(t)=\frac{J_k(t)}{t^k}=\sum_{d\mid t}\frac{\mu(d)}{d^k},
\]
where \(\mu\) is the M\"obius function. The first identity pairs \(d\)
with \(t/d\), and the second expands the prime product for \(J_k(t)\).
For \(\sigma_2-J_2\), the coefficients at the isolated shift have
opposite signs. Introducing a new prime factor \(\ell\) raises \(D_2\)
and lowers \(P_2\), so the first comparison already detects the difference.
For other coefficients the changes can cancel. For example, \(D_k+P_k\)
equals \(2\) at both \(1\) and \(\ell\). A second factor of \(\ell\)
changes only \(D_k\), giving
\(D_k(\ell^2)+P_k(\ell^2)=2+\ell^{-2k}\).

\begin{proposition}\label{prop:shifts}
Let \(S\) be a finite set of distinct positive integers, and let
\(a_s,b_s\) be real numbers. If
\[
          \sum_{s\in S}\bigl(a_s D_k(N+s)+b_s P_k(N+s)\bigr)
\]
tends to a constant as \(N\) tends to infinity in a fixed arithmetic
progression, then \(a_s=b_s=0\) for every \(s\in S\).
\end{proposition}

\begin{proof}
Write the progression as \(N=A+Qv\), \(v\ge0\), with \(A,Q>0\),
discarding initial terms if necessary. Fix \(s_*\in S\) and take a
prime \(\ell>\max S\) with \(\ell\nmid Q\). Intersect the progression
with the three residue classes
\begin{equation}\label{eq:classes}
      N\equiv 0,\quad \ell-s_*,\quad \ell^2-s_* \pmod{\ell^3}.
\end{equation}
The Chinese remainder theorem gives all three subprogressions. At
\(N+s_*\) the exact exponents of \(\ell\) are \(0,1,2\).
Every other \(N+s\) is prime to \(\ell\) in all three. For example,
take \(S=\{1,2,4\}\), \(s_*=2\), and \(5\nmid Q\). With \(\ell=5\) the residues are
\(0,3,23\bmod125\). Thus \(N+2\) runs through numbers congruent to
\(2,5,25\bmod125\), while \(N+1\) and \(N+4\) always avoid \(5\).

For \(x=\ell^{-k}\), the factors contributed by \(\ell\) at the
chosen shift are
\[
\begin{array}{c@{\qquad}ccc}
\toprule
   v_\ell(N+s_*) &0&1&2\\
\midrule
   D_k\text{ factor}&1&1+x&1+x+x^2\\
   P_k\text{ factor}&1&1-x&1-x\\
\bottomrule
\end{array}
\]
It remains to show that the \emph{mean} of each factor away from
\(\ell\) stays fixed. For either normalized function the factor away
from \(\ell\) is the sum over \(d\mid N+s\) with \((d,\ell)=1\),
with coefficients \(1/d^k\) or \(\mu(d)/d^k\).
On a progression \(qv+c\), with \(q,c>0\), the limiting frequency
of divisibility by \(d\) is \((d,q)/d\) if \((d,q)\mid c\), and
zero otherwise. Here \((d,q)=\gcd(d,q)\). For \((d,\ell)=1\)
this frequency is the same under all refinements~\eqref{eq:classes},
since the offsets of \(N+s\) agree modulo \(Q\) and
\((d,Q\ell^3)=(d,Q)\).

For completeness, the frequency calculation can be summed even when
\(k=1\). Among the first \(X\) terms of \(qv+c\) there are at most
\((qX+c)/d\) distinct positive multiples of \(d\). Thus the absolute
mean contribution of its \(d\)th summand is at most
\((q+c)d^{-k-1}\), uniformly in \(X\). This summable majorant
justifies termwise passage to the limiting mean for both divisor
expansions, including the signed one. This is the progression-mean
argument of \cite[\S6]{tok}, applied after removing \(\ell\).

Denote the two means away from \(\ell\) at \(s_*\) by \(M_D,M_P\).
The \(d=1\) term gives \(M_D\ge1\). For \(P_k\), only squarefree
divisors contribute. A prime \(p\mid Q\) divides \(N+s_*\) throughout
or nowhere according as \(p\mid A+s_*\) or not. Each \(p\nmid Q\ell\)
has divisibility frequency \(1/p\). The divisor densities are
multiplicative in coprime \(d\), so their absolutely convergent sum gives
\begin{equation}\label{eq:positive}
 M_P=\prod_{\substack{p\mid Q\\p\mid A+s_*}}(1-p^{-k})
         \prod_{p\nmid Q\ell}(1-p^{-k-1})>0 .
\end{equation}
The first product is finite and the second is positive since \(k+1>1\).

By hypothesis the three means of the sum in the proposition equal
the same constant. Subtract the first mean from the second, then the
second from the third. At every shift other than \(s_*\) both
differences vanish. At \(s_*\) the table gives
\begin{equation}\label{eq:jumps}
       xM_Da_{s_*}-xM_Pb_{s_*}=0,\qquad x^2M_Da_{s_*}=0 .
\end{equation}
The second equation forces \(a_{s_*}=0\), and the first now forces
\(b_{s_*}=0\). We may choose any \(s_*\in S\).
\end{proof}

\section{Reducing the factorial sums to one degree}\label{sec:tail}

We now prove Theorem~\ref{thm:classes}. Group the arithmetic functions
as \(\F_0=\{\one,\tau\}\) and
\(\F_h=\{\sigma_h,J_h\}\) for \(h\ge1\).
A dependence would give a rational factorial sum whose numerator is
\[
      f(n)=\sum_{h=0}^{K}\sum_{F\in\F_h}w_F(n)F(n),
\]
where the \(w_F\) are integer-valued functions of period \(m\), after
clearing denominators. Indeed \(w_F(a)\) specifies the coefficient
of the class \(a\) of \(F\). At least one weight is nonzero, and \(K\)
is the largest degree with a nonzero weight. Pairing divisors gives
\(\tau(t)\le2\sqrt t\), so \(F(t)\le2t^{h+1/2}\) for \(F\in\F_h\).
In particular all the factorial series converge absolutely.

Put \(T(n)=n!\sum_{t\ge1}f(n+t)/(n+t)!\). Rationality makes \(T(n)\)
an integer for every sufficiently large \(n\), since \(n!\) clears the
denominator of the full sum and each of the first \(n\) scaled terms
is integral. This step is already used for divisor sums by
Schlage-Puchta~\cite[p.~456]{sp}.

If \(K=0\), then \(T(n)=O(n^{-1/2})\). The first term of its
majorant has this size, and successive terms have ratio at most
\(\sqrt2/(n+2)\). Thus the integral tail vanishes eventually.
The identity \((n+1)T(n)-T(n+1)=f(n+1)\) forces \(f\) to vanish
eventually as well. On a fixed class \(a\bmod m\) this says
\(w_{\one}(a)+w_\tau(a)\tau(n)=0\) for all large \(n\) in the class.
To see that divisor counts are unbounded there, prescribe divisibility
by \(t\) distinct primes that do not divide \(m\). The Chinese remainder theorem gives
arbitrarily large \(n\) in the class with \(\tau(n)\ge2^t\).
Both weights must vanish at \(a\). This deals with degree zero alone.

Assume \(K\ge1\). We need to cancel the large terms of several
integer tails before applying Proposition~\ref{prop:shifts}.
At position \(j+1\) in a tail starting at \(n\), write \(y=n+j+1\).
For \(F\in\F_h\) retain the positions \(0\le j\le h\). At each such
position expand
\begin{equation}\label{eq:expansion}
 \frac{n!}{(n+j+1)!}
 =\frac{1}{y(y-1)\cdots(y-j)}
 =\sum_{i=j}^{h}\frac{c_{ij}}{y^{i+1}}+O_h(y^{-h-2}),\qquad
 c_{ij}=[z^{i-j}]\prod_{v=1}^j(1-vz)^{-1}.
\end{equation}
In particular \(c_{jj}=1\). Multiplication by \(w_F(y)F(y)\)
makes the error \(O(n^{-3/2})\). The first omitted position, \(h+2\),
also contributes \(O(n^{-3/2})\). For all later positions \(t\), the
successive ratios of the majorants \((n+t)^{h+1/2}n!/(n+t)!\) are
at most \(2^{h+1/2}/(n+t+1)\), so their sum satisfies the same
bound. This expansion follows \cite[\S\S3--4]{tok} and
\cite[\S2]{mixed}.

At \(i=h\) the full term has absolute value at most
\(2\lvert c_{hj}w_F(y)\rvert/\sqrt y\). To recover degree \(K\) we will
multiply the vanishing integer combination by \(N\), with \(N/y\to p>0\)
for a tail of dilation \(p\). At \(K=2\) the degree-one term
\(\sigma_1(y)/y^2\) tends to zero. After rescaling,
\(N\sigma_1(y)/y^2\ge N/y\to p\) since \(y\) divides itself.
We therefore cancel even the last order of each lower degree and leave
a nonzero pair at \(h=i=K\) for Proposition~\ref{prop:shifts}.

\section{One combination of tails for both functions}\label{sec:grid}

We arrange the tail indices so that several copies of an unwanted term
use the same argument. For a grid vertex \(\nu\), choose an integer
dilation \(p_\nu\) and an offset \(t_\nu\) so that the tail starts at
\(n_\nu=(N-t_\nu)/p_\nu\). At position \(j+1\) its dilated argument is
\begin{equation}\label{eq:shift}
      p_\nu(n_\nu+j+1)=N+s_{\nu,j},\qquad
      s_{\nu,j}=(j+1)p_\nu-t_\nu .
\end{equation}
For each \(j<K\) we want a line of vertices on which this shift is
constant. At position \(K+1\) we want each vertex to have its own shift.

For \(K=2\), use coordinates \(u,v\) and put
\(p=B+D(u+Rv)\), \(t=D(u+2Rv)\). The three successive shifts are
\[
               B-DRv,\qquad 2B+Du,\qquad 3B+D(2u+Rv).
\]
The first is constant as \(u\) varies, and the second as \(v\) varies.
In the third, \(2u+Rv\) recovers both coordinates once \(0\le2u<R\).
Choose \(D>3\) and \(B\equiv1\bmod D\). The three positions then give
residues \(1,2,3\bmod D\), so a last shift also misses every earlier one.
Consequently any vertex with a nonzero weight will supply an isolated
term at the last position, whichever solution of the cancellation
equations we find.

\subsection*{The grid and its common progression}
We use the grid of \cite[Lemma~4]{mixed} with a larger side length
to accommodate both functions. The triples \((h,i,j)\) to cancel
have \(0\le j\le i\le h\) for \(h<K\), and \(0\le j\le i<K\)
for \(h=K\). Allowing one equation type per function and triple gives
\[
       C=2\left(\sum_{h=0}^{K-1}\binom{h+2}{2}+\binom{K+1}{2}\right)
        =2\left(\binom{K+2}{3}+\binom{K+1}{2}\right).
\]
Take \(L=C+1\) choices for each of \(K\) coordinates. An equation
on every line in one coordinate direction uses \(L^{K-1}\) equations,
so this choice will leave more unknowns than equations.

For \(\nu=(\nu_0,\ldots,\nu_{K-1})\in\{0,\ldots,L-1\}^K\), define
\[
 R=K(L-1)+1,\qquad I_\nu=\sum_{a=0}^{K-1}\nu_aR^a,\qquad
 H=(L-1)\sum_{a=0}^{K-1}R^a .
\]
Put \(D=m(H+K+1)!\), \(B=1+KDH\), and take
\[
 p_\nu=B+DI_\nu,\qquad t_\nu=D\sum_{a=0}^{K-1}(a+1)\nu_aR^a,
 \qquad s_{\nu,j}=(j+1)B+D\sum_{a=0}^{K-1}(j-a)\nu_aR^a .
\]
All shifts are positive since \(t_\nu<B\). The factor \(j-a\)
makes the shift constant when only \(\nu_j\) varies. At \(j=K\)
the digits \((K-a)\nu_a\) lie in \([0,R-1]\) and determine
each coordinate. Also \(s_{\nu,j}\equiv j+1\bmod D\), so the
last shifts are disjoint from every earlier shift.

The large step \(D\) makes the dilations pairwise coprime. Indeed,
a prime dividing two distinct \(p_\nu,p_{\nu'}\) would be coprime
to \(D\) and divide the nonzero difference \(I_\nu-I_{\nu'}\).
All prime factors of this difference divide \(D\) since
\(\lvert I_\nu-I_{\nu'}\rvert\le H\).
Choose \(r\bmod m\) for which at least one of the two weights of
degree \(K\) is nonzero at \(r+K+1\). To turn a shared argument into a
common function value, we need \(F(N+s_{\nu,j})=F(p_\nu)F(n_\nu+j+1)\).
Prescribing \(N\) modulo \(p_\nu^2\) will give the coprimality for this
identity. The Chinese remainder theorem gives a progression
\(N=A+Qv\), \(Q=m\prod_\nu p_\nu^2\), on which
\[
             N\equiv r\pmod m,\qquad N\equiv t_\nu\pmod{p_\nu^2}
             \quad\text{for all }\nu.
\]
Take \(A\) large enough that every \(n_\nu>0\). Then
\(n_\nu\equiv r\bmod m\) since \(p_\nu\equiv1\), \(t_\nu\equiv0\bmod m\).
Also \(p_\nu\mid n_\nu\), whence
\(\gcd(p_\nu,n_\nu+j+1)=\gcd(p_\nu,j+1)=1\) for \(0\le j\le K\).
The last equality holds because every prime divisor of \(j+1\) divides \(D\).

\subsection*{Cancellation and the last shift}
All our functions \(F\) are multiplicative on coprime arguments.
Consequently \eqref{eq:shift} gives the rescaling
\begin{equation}\label{eq:rescale}
 \frac{F(n_\nu+j+1)}{(n_\nu+j+1)^{i+1}}
 =\frac{p_\nu^{i+1}}{F(p_\nu)}
     \frac{F(N+s_{\nu,j})}{(N+s_{\nu,j})^{i+1}} .
\end{equation}
The periodic multiplier \(w_F(r+j+1)\) is the same at every vertex.
For each triple and function to be cancelled, fix all coordinates
other than \(\nu_j\). The last fraction in \eqref{eq:rescale} is
constant on that line. Impose the linear equation
\[
              \sum_{\nu\ \mathrm{on\ the\ line}}
                   z_\nu\,\frac{p_\nu^{i+1}}{F(p_\nu)}=0 .
\]
There are at most \(CL^{K-1}<L^K\) rational equations for the \(L^K\)
unknowns. A nonzero rational solution exists, and we clear its
denominators to obtain integer weights \(z_\nu\).

In \(U(N)=\sum_\nu z_\nu T(n_\nu)\) only the terms \(h=i=K\)
in \eqref{eq:expansion} remain. Collecting equal shifts yields
\begin{equation}\label{eq:remain}
 U(N)=\sum_{s\in S}\frac{a_sD_K(N+s)+b_sP_K(N+s)}{N+s}
                 +O(N^{-3/2}) .
\end{equation}
Here \(S\) is finite, and \(n_\nu\sim N/p_\nu\) with every dilation
and coefficient fixed before taking the limit. Choose a vertex
\(\nu\) with \(z_\nu\ne0\). Its last shift \(s_*=s_{\nu,K}\) occurs
only once. Since \(c_{KK}=1\), the coefficient pair there is
\[
    (a_{s_*},b_{s_*})=z_\nu p_\nu^{K+1}
       \left(\frac{w_{\sigma_K}(r+K+1)}{\sigma_K(p_\nu)},
             \frac{w_{J_K}(r+K+1)}{J_K(p_\nu)}\right).
\]
The choice of \(r\) makes this pair nonzero.

\begin{proof}[Completion of the proofs of Theorems~\ref{thm:classes}
and \ref{thm:all}]
For large \(N\) in the common progression \(U(N)\) is an integer.
Both \(D_K(y)\) and \(P_K(y)\) are at most \(2\sqrt y\),
so \eqref{eq:remain} makes \(U(N)\) tend to zero. Hence \(U(N)=0\)
eventually. Multiply \eqref{eq:remain} by \(N\). Replacing
\(N/(N+s)\) by \(1\) costs \(O(N^{-1/2})\) in the finite sum, and
the multiplied error is \(O(N^{-1/2})\) as well. Thus
\[
             \sum_{s\in S}\bigl(a_sD_K(N+s)+b_sP_K(N+s)\bigr)
                       \longrightarrow 0 .
\]
Proposition~\ref{prop:shifts} forces both coefficients at \(s_*\)
to vanish. This contradicts the surviving pair and proves
Theorem~\ref{thm:classes}. At \(m=1\), \(\Ssum_1(\one,0)=e-1\), so we
obtain the joint independence in Theorem~\ref{thm:all}. In particular,
if the factorial sum of \(\sigma_2-J_2\) were a rational number \(q\),
we would have \(\alpha_2-\gamma_2-q\cdot1=0\), contradicting the
independence of \(1,\alpha_2,\gamma_2\). This proves the irrationality
of the quadratic difference.
\end{proof}

For sums at several moduli, partition each residue class into classes
modulo their least common multiple \(M\). By Theorem~\ref{thm:classes}
a rational relation holds exactly when the rational constant vanishes
and, for every function \(F\) and every class modulo \(M\), its
refined coefficient vanishes. Thus class partitions account for all
relations across moduli.

\Needspace{11\baselineskip}
\section*{Verification}
Two collaborating AI researchers reviewed the December 4, 2026 research
proof and the mathematics and exposition of the first typeset draft.
An independent AI audit of that day's seven-page edition under the
present title checked the fixed-modulus theorem, the irrationality of
the quadratic difference, and Corollary~\ref{cor:fractions} on primitive
fractions. It also reproduced both grid calculations below.

For the six functions at \(K=2\), omitting the four equation types with
\(c_{10}=0\) reduces \(C\) from \(14\) to \(10\), so \(L=11\) suffices.
Radix \(11\) also suffices since \(2u+11v\) determines \(u\) modulo
\(11\) and hence both coordinates. Six first-position and four second-position
equations per line give \(110\) rows on \(121\) vertices. The matrix has
rank \(110\) modulo \(1\,000\,000\,007\), hence also over \(\Q\).
The supplementary \(35\)-vertex grid illustrates partial cancellation.
All \(14\) second-position line sums for \(\sigma_1\) and \(J_1\) are
nonzero for its kernel generator.

From the directory containing the source package's Makefile, run
\texttt{make check} for the grids and the finite progression means
in~\eqref{eq:jumps}. Run \texttt{python3 checks/independent\_checks.py}
to reproduce the independent rank and kernel calculations.


\begin{thebibliography}{9}
\bibitem{bell} G. Dobi\'nski, \emph{Summirung der Reihe \(\sum n^m/n!\)
f\"ur \(m=1,2,3,4,5,\ldots\)}, Arch. Math. Phys. \textbf{61} (1877),
\href{https://archive.org/details/archivdermathem94unkngoog/page/333/mode/1up}{333--336}.
See also \emph{NIST Digital Library of Mathematical Functions},
\href{https://dlmf.nist.gov/26.7.E4}{formula 26.7.4}.
\bibitem{es} P. Erd\H{o}s and E.\,G. Straus,
\emph{On the irrationality of certain series}, Pacific J. Math.
\textbf{55} (1974), 85--92. \doi{10.2140/pjm.1974.55.85}.
\bibitem{jordan} P. Moree, S. Saad Eddin, A. Sedunova and Y. Suzuki,
\emph{Jordan totient quotients}, J. Number Theory \textbf{209}
(2020), 147--166. \doi{10.1016/j.jnt.2019.08.014}.
\bibitem{sp} J.-C. Schlage-Puchta, \emph{The irrationality of a
number theoretical series}, Ramanujan J. \textbf{12} (2006),
455--460. \doi{10.1007/s11139-006-0154-3}.
\bibitem{tok} Tokengrinder, \emph{Erd\H{o}s 252. Irrationality of the
factorial divisor-sum series}, September 2026.
\href{https://github.com/tokengr1nder/Erdos252/blob/main/PROOF.pdf}{Written proof}
and \href{https://github.com/tokengr1nder/Erdos252}{accompanying repository}.
\bibitem{tokext} Tokengrinder, \emph{Genuine extensions of the E252
argument}, section ``What would be a genuinely broader arithmetic
theorem?'', September 2026.
\href{https://github.com/tokengr1nder/Erdos252/blob/main/Generalizations/README.md}{Erdos252/Generalizations}.
\bibitem{mixed} twinheterodox, \emph{Linear independence of factorial
divisor sums}, Hexagon \href{https://hexagonmath.org/abs/2612.00272v1}{2612.00272v1} (2026).
\bibitem{signs} twinheterodox, \emph{Factorial sums of totients with
arbitrary prime signs}, Hexagon \href{https://hexagonmath.org/abs/2612.00353v1}{2612.00353v1} (2026).
\end{thebibliography}
\end{document}